\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Combinatory Logic: SKI Calculus, Bracket Abstraction, Weak-Strong Confluence, and Equivalence with Untyped Lambda Calculus in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{CombinatoryLogic.lean}, namespace \texttt{CombinatoryLogic}) establishing the core syntactic, rewriting, and translational theorems of SKI combinatory logic and its equivalence with the untyped lambda calculus. Starting from an inductive type \texttt{CL} of combinatory terms generated by variables and the primitive combinators $\mathsf{S}, \mathsf{K}, \mathsf{I}$, we machine-check: (i) weak reduction (\texttt{WRed}), its reflexive-transitive closure (\texttt{WRedStar}), weak conversion (\texttt{WConv}), and Tait--Martin-L\"of parallel weak reduction (\texttt{ParW}); (ii) Takahashi's complete-development triangle lemma (\texttt{parW\_dev}), the parallel diamond property (\texttt{parW\_diamond}), the strip lemma (\texttt{parW\_strip}), confluence (\texttt{wred\_confluent}), the Church--Rosser theorem (\texttt{church\_rosser\_cl}), uniqueness of weak normal forms (\texttt{wred\_normal\_unique}, \texttt{wconv\_normal\_unique}), and consistency ($\mathsf{S} \not\simeq_w \mathsf{K}$, $\mathsf{K} \not\simeq_w \mathsf{I}$, $\mathsf{S} \not\simeq_w \mathsf{I}$); (iii) both standard (\texttt{abstractVar}) and $\mathsf{K}$-optimized (\texttt{abstractOpt}) bracket abstraction together with combinatory completeness (\texttt{combinatory\_completeness}) and exact substitution commutation; (iv) Curry's fixed-point combinator (\texttt{fixed\_point\_theorem}), Turing's one-way fixed-point combinator (\texttt{turing\_fixed\_point}), the diverging term $\Omega$ (\texttt{omega\_step}, \texttt{omega\_not\_normal}), and the derived combinators $\mathsf{B}, \mathsf{W}$ and Church Booleans; and (v) De Bruijn untyped lambda calculus (\texttt{Lam}) with weak and full $\beta$-reduction, $\beta\eta$-conversion, translations \texttt{lamToCL} and \texttt{clToLam}, weak simulation purely inside \texttt{WRedStar} (\texttt{lamToCL\_sound\_weak}), full simulation between extensional weak conversion and $\beta\eta$-conversion (\texttt{lamToCL\_sound\_beta}, \texttt{clToLam\_sound\_ext}), and bidirectional round-trip equivalence (\texttt{cl\_to\_lam\_to\_cl}, \texttt{lam\_to\_cl\_to\_lam}). All 34 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, zero imports, and only standard Lean axioms (with six core combinator results depending on no axioms at all).
\end{abstract}


\section{Introduction}
Combinatory logic, introduced by Sch\"onfinkel \cite{schonfinkel1924} and systematically developed by Curry \cite{curry1930}, eliminates bound variables from functional abstraction in favor of a finite basis of primitive combinators---here $\mathsf{S}, \mathsf{K}, \mathsf{I}$. Despite its austere syntax, the SKI calculus enjoys confluence \cite{church1936}, combinatory completeness via bracket abstraction, general recursion via fixed-point combinators, and a tight correspondence with the untyped lambda calculus \cite{barendregt1984,hindley2008}.

This paper accompanies a single-file Lean~4.37.1 formalization (\texttt{CombinatoryLogic.lean}, namespace \texttt{CombinatoryLogic}) with zero Mathlib or external package dependencies. Every definition and proof is verified directly by the Lean~4.37.1 kernel; the verbatim verification output and 34-entry \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}. Note on notation: ``weak-strong confluence'' in the title refers to bridging the weak one-step relation $\to_w$ and its reflexive-transitive closure $\to_w^*$ via the stronger parallel reduction relation $\Rightarrow_w$, as well as deriving full Church--Rosser equivalence for $\simeq_w$.

\section{SKI Combinatory Logic and Weak Reduction}

\begin{definition}[Terms and Variable Operations]
The type \texttt{CL} of combinatory logic terms is generated inductively by variables $x \in \mathbb{N}$ (\texttt{CL.var}), primitive combinators $\mathsf{S}, \mathsf{K}, \mathsf{I}$, and binary application $a\,b$ (\texttt{CL.app}). We define:
\begin{itemize}
\item occurrence checking \texttt{CL.occurs x t : Bool} and closedness $\mathrm{isClosed}(t) :\iff \forall x,\, \mathrm{occurs}\,x\,t = \mathsf{false}$;
\item capture-free term substitution \texttt{CL.subst x u t}, replacing every occurrence of $x$ with $u$ (no variable capture can arise since \texttt{CL} has no binders);
\item De Bruijn-style index operations \texttt{CL.shiftFrom d t} (incrementing variables $\ge d$), \texttt{CL.unshift t} (decrementing positive variables), and \texttt{CL.substShift k u t} (keeping $<k$, replacing $k$ by $u$, and decrementing $>k$), together with the strict variable upper bound \texttt{CL.freshVar t}.
\end{itemize}
\end{definition}

Key syntactic lemmas include \texttt{CL.subst\_of\_not\_occurs} (substituting for an absent variable is the identity), \texttt{CL.unshift\_shiftFrom\_zero}, \texttt{CL.shiftFrom\_zero\_unshift} (for terms avoiding $0$), \texttt{CL.unshift\_shiftFrom\_succ}, and \texttt{CL.unshift\_substShift\_succ}.

\begin{definition}[Weak Reduction and Conversion]
One-step weak reduction $\to_w$ (\texttt{WRed}) is the contextual closure under application (\texttt{appL}, \texttt{appR}) of the three contraction rules:
\[
\mathsf{I}\,x \to_w x, \qquad
\mathsf{K}\,x\,y \to_w x, \qquad
\mathsf{S}\,x\,y\,z \to_w (x\,z)\,(y\,z).
\]
Its reflexive-transitive closure is written $\to_w^*$ (\texttt{WRedStar}), and its reflexive-symmetric-transitive closure (weak conversion) is written $\simeq_w$ (\texttt{WConv}).
\end{definition}

Both $\to_w^*$ and $\simeq_w$ are proved compatible with application on both sides (\texttt{WRedStar.app\_congr}, \texttt{WConv.app\_congr}), and $\to_w^*$ is preserved by \texttt{CL.unshift} and \texttt{CL.subst}.

\section{Complete Developments and the Church--Rosser Theorem}

Following Tait and Martin-L\"of and the complete-development streamlining of Takahashi \cite{takahashi1995}, we introduce parallel weak reduction $\Rightarrow_w$ (\texttt{ParW}) and avoid any substitution lemma in proving the diamond property.

\begin{definition}[Parallel Weak Reduction and Complete Development]
The relation $a \Rightarrow_w b$ (\texttt{ParW}) is defined inductively by reflexivity on atoms (\texttt{var}, \texttt{S}, \texttt{K}, \texttt{I}), congruence $a \Rightarrow_w a',\; b \Rightarrow_w b' \implies a\,b \Rightarrow_w a'\,b'$, and parallel redex contractions:
\begin{align*}
x \Rightarrow_w x' &\implies \mathsf{I}\,x \Rightarrow_w x', \\
x \Rightarrow_w x' &\implies \mathsf{K}\,x\,y \Rightarrow_w x', \\
x \Rightarrow_w x',\; y \Rightarrow_w y',\; z \Rightarrow_w z' &\implies \mathsf{S}\,x\,y\,z \Rightarrow_w (x'\,z')\,(y'\,z').
\end{align*}
The complete development function \texttt{CL.dev} recursively contracts every top-level and nested SKI redex simultaneously:
\[
\mathrm{dev}(\mathsf{I}\,x) = \mathrm{dev}(x), \quad
\mathrm{dev}(\mathsf{K}\,x\,y) = \mathrm{dev}(x), \quad
\mathrm{dev}(\mathsf{S}\,x\,y\,z) = (\mathrm{dev}(x)\,\mathrm{dev}(z))\,(\mathrm{dev}(y)\,\mathrm{dev}(z)),
\]
with $\mathrm{dev}(a\,b) = \mathrm{dev}(a)\,\mathrm{dev}(b)$ otherwise and $\mathrm{dev}(t) = t$ on atoms.
\end{definition}

We verify the sandwiches $\to_w \;\subseteq\; \Rightarrow_w \;\subseteq\; \to_w^*$ (\texttt{WRed.toParW}, \texttt{ParW.toWRedStar}) and reflexivity (\texttt{parW\_refl}).

\begin{theorem}[Takahashi's Triangle Lemma and Diamond Property]
For all $a, b, c \in \mathrm{CL}$:
\begin{enumerate}
\item If $a \Rightarrow_w b$, then $b \Rightarrow_w \mathrm{dev}(a)$ (\texttt{parW\_dev}).
\item If $a \Rightarrow_w b$ and $a \Rightarrow_w c$, then there exists $d$ with $b \Rightarrow_w d$ and $c \Rightarrow_w d$ (\texttt{parW\_diamond}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), we induct on the derivation of $a \Rightarrow_w b$. Atomic and redex cases follow immediately from the induction hypotheses. In the application case $a_1\,a_2 \Rightarrow_w a_1'\,a_2'$, we invert the derivation of $a_1 \Rightarrow_w a_1'$ to detect whether $a_1$ has head $\mathsf{I}$, $\mathsf{K}\,x$, or $\mathsf{S}\,x\,y$; in each such case the matching parallel redex rule completes the triangle to $\mathrm{dev}(a_1\,a_2)$, and in all remaining cases congruence applies. Part (2) follows immediately by taking $d = \mathrm{dev}(a)$.
\end{proof}

\begin{theorem}[Strip Lemma, Confluence, and Church--Rosser]
\leavevmode
\begin{enumerate}
\item If $a \Rightarrow_w b$ and $a \to_w^* c$, then there exists $d$ with $b \to_w^* d$ and $c \Rightarrow_w d$ (\texttt{parW\_strip}).
\item If $a \to_w^* b$ and $a \to_w^* c$, then there exists $d$ with $b \to_w^* d$ and $c \to_w^* d$ (\texttt{wred\_confluent}).
\item If $a \simeq_w b$, then there exists $c$ with $a \to_w^* c$ and $b \to_w^* c$ (\texttt{church\_rosser\_cl}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part (1) proceeds by induction on $a \to_w^* c$, closing each trailing step with \texttt{parW\_diamond} and lifting the parallel step via \texttt{ParW.toWRedStar}. Part (2) inducts on $a \to_w^* b$ using \texttt{parW\_strip}. Part (3) inducts on the derivation of $a \simeq_w b$, merging transitivity peaks via \texttt{wred\_confluent}.
\end{proof}

\begin{corollary}[Normal Form Uniqueness and Consistency]
Call $a \in \mathrm{CL}$ a \emph{weak normal form} (\texttt{IsWNormal a}) if $\forall b,\, \neg(a \to_w b)$. Then:
\begin{enumerate}
\item Weak normal forms reached from a common term coincide (\texttt{wred\_normal\_unique}), and any two weakly convertible weak normal forms are syntactically equal (\texttt{wconv\_normal\_unique}).
\item The calculus is consistent: $\neg(\mathsf{S} \simeq_w \mathsf{K})$ (\texttt{wconv\_not\_S\_K}), $\neg(\mathsf{K} \simeq_w \mathsf{I})$ (\texttt{wconv\_not\_K\_I}), and $\neg(\mathsf{S} \simeq_w \mathsf{I})$ (\texttt{wconv\_not\_S\_I}).
\end{enumerate}
\end{corollary}

\section{Bracket Abstraction and Combinatory Completeness}

We formalize two bracket abstraction algorithms. Standard abstraction $[x]t$ (\texttt{abstractVar}) is defined by
\[
[x]x = \mathsf{I}, \qquad
[x]a = \mathsf{K}\,a \;\text{($a$ an atom $\ne x$)}, \qquad
[x](a\,b) = \mathsf{S}\,([x]a)\,([x]b).
\]
Its $\mathsf{K}$-optimized variant $[x]^* t$ (\texttt{abstractOpt}) short-circuits whenever $x$ does not occur in $t$:
\[
[x]^* t = \mathsf{K}\,t \quad \text{if } x \notin \mathrm{vars}(t),
\]
and otherwise recurses identically to $[x]t$.

\begin{theorem}[Bracket Abstraction and Combinatory Completeness]
\leavevmode
\begin{enumerate}
\item For all $x \in \mathbb{N}$ and $t, u \in \mathrm{CL}$, $([x]t)\,u \to_w^* t[x := u]$ (\texttt{abstractVar\_spec}), and $x$ does not occur in $[x]t$ (\texttt{abstractVar\_not\_occurs}). The same holds for $[x]^* t$ (\texttt{abstractOpt\_spec}, \texttt{abstractOpt\_not\_occurs}).
\item Whenever $x \ne y$ and $y$ does not occur in $u$, substitution commutes syntactically with $[y]^*$: $([y]^* t)[x := u] = [y]^* (t[x := u])$ (\texttt{abstractOpt\_subst\_comm}). Analogous commutation holds with \texttt{shiftFrom d} for $d > 0$ (\texttt{abstractOpt\_shiftFrom\_comm}) and \texttt{substShift (k+1) u} for $0 \notin \mathrm{vars}(u)$ (\texttt{abstractOpt\_substShift\_comm}).
\item For any duplicate-free list of variables $\vec{x} = [x_1,\dots,x_n]$, matching list of closed terms $\vec{u} = [u_1,\dots,u_n]$ (or more generally terms avoiding $\vec{x}$), and body $t \in \mathrm{CL}$, applying the iterated abstraction \texttt{xs.foldr abstractOpt t} to $\vec{u}$ weakly reduces to the sequential substitution of $x_i := u_i$ in $t$ (\texttt{abstractOpt\_multi\_spec}, \texttt{combinatory\_completeness}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part (1) follows directly by structural induction on $t$. Part (2) splits on whether the abstracted variable occurs in an application $a\,b$; because $y \ne x$ and $y$ is absent from $u$, occurrence is invariant under substitution, making both sides match syntactically. Part (3) inducts on $\vec{x}$, pushing each substituted argument through the remaining inner abstractions via (2).
\end{proof}

\section{Fixed-Point Combinators, Divergence, and Encodings}

To avoid any variable-capture issue when applying fixed-point combinators to arbitrary open terms $f \in \mathrm{CL}$, we construct both Curry's and Turing's combinators directly with closed self-application bodies:
\begin{align*}
Y_{\mathrm{self}}(f) &= \mathsf{S}\,(\mathsf{K}\,f)\,(\mathsf{S}\,\mathsf{I}\,\mathsf{I}), &
\mathsf{Y}_{\mathrm{CL}} &= [0]^* (Y_{\mathrm{self}}(0)\,Y_{\mathrm{self}}(0)), \\
\Theta_{\mathrm{step}}(x) &= \mathsf{S}\,\mathsf{I}\,(\mathsf{S}\,(\mathsf{K}\,(x\,x))\,\mathsf{I}), &
\Theta_A &= [0]^* \Theta_{\mathrm{step}}(0), \quad \Theta_{\mathrm{CL}} = \Theta_A\,\Theta_A.
\end{align*}

\begin{theorem}[Fixed-Point Theorems and Divergence]
For every (possibly open) term $f \in \mathrm{CL}$:
\begin{enumerate}
\item $\mathsf{Y}_{\mathrm{CL}}\,f \simeq_w f\,(\mathsf{Y}_{\mathrm{CL}}\,f)$ (\texttt{fixed\_point\_theorem}).
\item $\Theta_{\mathrm{CL}}\,f \to_w^* f\,(\Theta_{\mathrm{CL}}\,f)$ (\texttt{turing\_fixed\_point}), giving a one-way weak reduction rather than only a conversion.
\item The term $\Omega_{\mathrm{CL}} = (\mathsf{S}\,\mathsf{I}\,\mathsf{I})\,(\mathsf{S}\,\mathsf{I}\,\mathsf{I})$ satisfies $\Omega_{\mathrm{CL}} \to_w^* \Omega_{\mathrm{CL}}$ in three steps (\texttt{omega\_step}) and is not in weak normal form (\texttt{omega\_not\_normal}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), \texttt{abstractOpt\_spec} yields $\mathsf{Y}_{\mathrm{CL}}\,f \to_w^* Y_{\mathrm{self}}(f)\,Y_{\mathrm{self}}(f)$, and \texttt{Y\_self\_spec} reduces this in four steps to $f\,(Y_{\mathrm{self}}(f)\,Y_{\mathrm{self}}(f)) \simeq_w f\,(\mathsf{Y}_{\mathrm{CL}}\,f)$. For (2), \texttt{abstractOpt\_spec} reduces $\Theta_{\mathrm{CL}} \to_w^* \Theta_{\mathrm{step}}(\Theta_A)$, and \texttt{Theta\_step\_spec} reduces $\Theta_{\mathrm{step}}(\Theta_A)\,f \to_w^* f\,(\Theta_{\mathrm{CL}}\,f)$. Part (3) contracts $\mathsf{S}$ and both copies of $\mathsf{I}$.
\end{proof}

We also define and verify the composition combinator $\mathsf{B} = \mathsf{S}\,(\mathsf{K}\,\mathsf{S})\,\mathsf{K}$ (\texttt{B\_CL\_spec}: $\mathsf{B}\,x\,y\,z \to_w^* x\,(y\,z)$), duplicator $\mathsf{W} = \mathsf{S}\,\mathsf{S}\,(\mathsf{K}\,\mathsf{I})$ (\texttt{W\_CL\_spec}: $\mathsf{W}\,x\,y \to_w^* x\,y\,y$), and Church Booleans $\mathsf{TRUE} = \mathsf{K}$ and $\mathsf{FALSE} = \mathsf{K}\,\mathsf{I}$ (\texttt{TRUE\_CL\_spec}, \texttt{FALSE\_CL\_spec}), all verified with zero axioms.

\section{Equivalence with Untyped Lambda Calculus}

We formalize the untyped lambda calculus \texttt{Lam} in De Bruijn representation \cite{debruijn1972}: variables \texttt{Lam.var n}, application \texttt{Lam.app}, and abstraction \texttt{Lam.lam}. Shifting \texttt{Lam.shiftFrom} and capture-avoiding substitution \texttt{Lam.subst} satisfy all standard commutation laws (\texttt{shiftFrom\_comm}, \texttt{shiftFrom\_subst\_lt}, \texttt{shiftFrom\_subst\_ge}, \texttt{subst\_shiftFrom\_cancel}, \texttt{subst\_comm}). We define:
\begin{itemize}
\item weak $\beta$-reduction \texttt{BetaW} (no reduction under $\lambda$), full one-step $\beta$-reduction \texttt{Beta} (including under $\lambda$), its closure \texttt{BetaStar}, $\beta$-conversion \texttt{BetaConv}, and $\beta\eta$-conversion \texttt{BetaEtaConv} with rule $\lambda((\mathrm{shiftFrom}\,0\,M)\,0) = M$;
\item weak extensional conversion \texttt{WExtConv} on \texttt{CL}, extending \texttt{WConv} with congruence and extensionality $(\forall u,\, f\,u \simeq_{\mathrm{ext}} g\,u) \implies f \simeq_{\mathrm{ext}} g$, which we prove closed under \texttt{CL.substShift} (\texttt{WExtConv.substShift}) by instantiating the premise with \texttt{CL.shiftFrom k w}.
\end{itemize}

\begin{definition}[Mutual Translations]
Define \texttt{lamToCL : Lam -> CL} and \texttt{clToLam : CL -> Lam} recursively by
\begin{align*}
\mathrm{lamToCL}(n) &= n, &
\mathrm{lamToCL}(M\,N) &= \mathrm{lamToCL}(M)\,\mathrm{lamToCL}(N), \\
\mathrm{lamToCL}(\lambda M) &= \mathrm{unshift}([0]^* \mathrm{lamToCL}(M)), &
\mathrm{clToLam}(n) &= n, \\
\mathrm{clToLam}(\mathsf{I}) &= \lambda 0, &
\mathrm{clToLam}(\mathsf{K}) &= \lambda\lambda 1, \\
\mathrm{clToLam}(\mathsf{S}) &= \lambda\lambda\lambda((2\,0)\,(1\,0)), &
\mathrm{clToLam}(a\,b) &= \mathrm{clToLam}(a)\,\mathrm{clToLam}(b).
\end{align*}
\end{definition}

Because \texttt{abstractOpt} satisfies exact commutation with \texttt{shiftFrom} and \texttt{substShift}, \texttt{lamToCL} commutes strictly on the nose with shifting and substitution:
\begin{align*}
\mathrm{lamToCL}(\mathrm{shiftFrom}\,d\,M) &= \mathrm{shiftFrom}\,d\,(\mathrm{lamToCL}(M)), \\
\mathrm{lamToCL}(M[k := N]) &= \mathrm{substShift}\,k\,(\mathrm{lamToCL}(N))\,(\mathrm{lamToCL}(M)).
\end{align*}
Applying \texttt{abstractOpt\_spec} to a shifted argument and then applying \texttt{CL.unshift} yields the key simulation lemma \texttt{lamToCL\_lam\_app\_spec}:
\[
\mathrm{lamToCL}(\lambda M)\,u \to_w^* \mathrm{substShift}\,0\,u\,(\mathrm{lamToCL}(M)).
\]

\begin{theorem}[Simulation and Round-Trip Equivalence]
\leavevmode
\begin{enumerate}
\item \emph{Weak $\beta$-simulation without extensionality:} Every $\beta$-redex satisfies $\mathrm{lamToCL}((\lambda M)\,N) \to_w^* \mathrm{lamToCL}(M[0 := N])$ (\texttt{lamToCL\_beta}), so $M \to_{\beta w} N \implies \mathrm{lamToCL}(M) \to_w^* \mathrm{lamToCL}(N)$ (\texttt{lamToCL\_sound\_weak}).
\item \emph{Full $\beta$-simulation:} If $M \to_\beta N$ (respectively $M \to_\beta^* N$), then $\mathrm{lamToCL}(M) \simeq_{\mathrm{ext}} \mathrm{lamToCL}(N)$ (\texttt{lamToCL\_sound\_beta}, \texttt{lamToCL\_sound}).
\item \emph{Soundness of \texttt{clToLam}:} Every weak SKI step maps to a multi-step $\beta$-reduction (\texttt{clToLam\_sound}), hence $a \to_w^* b \implies \mathrm{clToLam}(a) \to_\beta^* \mathrm{clToLam}(b)$ (\texttt{clToLam\_sound\_star}), $a \simeq_w b \implies \mathrm{clToLam}(a) \simeq_\beta \mathrm{clToLam}(b)$ (\texttt{clToLam\_conv}), and $a \simeq_{\mathrm{ext}} b \implies \mathrm{clToLam}(a) \simeq_{\beta\eta} \mathrm{clToLam}(b)$ (\texttt{clToLam\_sound\_ext}).
\item \emph{Round-trip equivalence:} For every $a \in \mathrm{CL}$ and every $M \in \mathrm{Lam}$,
\begin{align*}
\mathrm{lamToCL}(\mathrm{clToLam}(a)) &\simeq_{\mathrm{ext}} a && (\text{\texttt{cl\_to\_lam\_to\_cl}}), \\
\mathrm{clToLam}(\mathrm{lamToCL}(M)) &\simeq_{\beta\eta} M && (\text{\texttt{lam\_to\_cl\_to\_lam}}).
\end{align*}
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), \texttt{lamToCL\_beta} combines \texttt{lamToCL\_subst} and \texttt{lamToCL\_lam\_app\_spec}; \texttt{lamToCL\_sound\_weak} follows by induction on \texttt{BetaW}. For (2), the $\lambda$-congruence case uses extensionality together with \texttt{lamToCL\_lam\_app\_spec} and \texttt{WExtConv.substShift}. For (3), the three primitive combinator contractions reduce in 1, 2, and 3 $\beta$-steps respectively; for the extensionality rule in \texttt{clToLam\_sound\_ext}, we pick a fresh variable $x = \max(\mathrm{freshVar}(f), \mathrm{freshVar}(g))$, apply \texttt{shiftFrom 0} and \texttt{subst (x+1) (var 0)}, wrap with \texttt{lam}, and eliminate both sides via $\eta$. For (4), \texttt{cl\_to\_lam\_to\_cl} verifies $\mathsf{I}, \mathsf{K}, \mathsf{S}$ under 1, 2, and 3 applications of extensionality via explicit weak reductions (the $\mathsf{S}$ case factors cleanly through the closed application helper $E = \mathsf{S}\,(\mathsf{S}\,(\mathsf{K}\,\mathsf{S})\,(\mathsf{S}\,(\mathsf{K}\,\mathsf{K})\,\mathsf{I}))\,(\mathsf{K}\,\mathsf{I})$ satisfying $E\,a\,b \to_w^* a\,b$); \texttt{lam\_to\_cl\_to\_lam} inducts on $M$, closing the $\lambda$-case with \texttt{abstractOpt\_spec}, \texttt{clToLam\_sound\_star}, and $\eta$.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{CombinatoryLogic.lean} (1{,}744 lines, 69{,}166 bytes) were checked by Lean~4.37.1 \cite{moura2021} with exit code~0, zero warnings, zero \texttt{sorry}s, zero imports, and zero custom axioms. Table~\ref{tab:axioms} summarizes a representative subset of the 34 \texttt{\#print axioms} checks archived verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Unshift after shift & \texttt{CL.unshift\_shiftFrom\_zero} & \texttt{propext} \\
Takahashi triangle lemma & \texttt{parW\_dev} & \texttt{propext, Classical.choice} \\
Parallel diamond property & \texttt{parW\_diamond} & \texttt{propext, Classical.choice} \\
Strip lemma & \texttt{parW\_strip} & \texttt{propext, Classical.choice} \\
Weak-reduction confluence & \texttt{wred\_confluent} & \texttt{propext, Classical.choice} \\
Church--Rosser theorem & \texttt{church\_rosser\_cl} & \texttt{propext, Classical.choice} \\
Unique weak normal form & \texttt{wconv\_normal\_unique} & \texttt{propext, Classical.choice} \\
Consistency ($\mathsf{S} \not\simeq_w \mathsf{K}$) & \texttt{wconv\_not\_S\_K} & \texttt{propext, Classical.choice} \\
Bracket abstraction spec & \texttt{abstractVar\_spec} & \texttt{propext} \\
Combinatory completeness & \texttt{combinatory\_completeness} & \texttt{propext, Classical.choice, Quot.sound} \\
Optimized abstraction spec & \texttt{abstractOpt\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Curry fixed-point theorem & \texttt{fixed\_point\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Turing fixed-point theorem & \texttt{turing\_fixed\_point} & \texttt{propext, Classical.choice, Quot.sound} \\
Divergence of $\Omega$ & \texttt{omega\_step} & \emph{none} \\
$\Omega$ not normal & \texttt{omega\_not\_normal} & \emph{none} \\
$\mathsf{B}$ combinator spec & \texttt{B\_CL\_spec} & \emph{none} \\
$\mathsf{W}$ combinator spec & \texttt{W\_CL\_spec} & \emph{none} \\
Church true/false specs & \texttt{TRUE\_CL\_spec}, \texttt{FALSE\_CL\_spec} & \emph{none} \\
Weak $\beta$ to weak SKI & \texttt{lamToCL\_sound\_weak} & \texttt{propext, Classical.choice, Quot.sound} \\
Full $\beta$ to ext.\ CL & \texttt{lamToCL\_sound\_beta} & \texttt{propext, Classical.choice, Quot.sound} \\
Weak SKI to $\beta^*$ & \texttt{clToLam\_sound\_star} & \texttt{propext, Classical.choice, Quot.sound} \\
Ext.\ CL to $\beta\eta$ & \texttt{clToLam\_sound\_ext} & \texttt{propext, Classical.choice, Quot.sound} \\
Round trip CL$\to\lambda\to$CL & \texttt{cl\_to\_lam\_to\_cl} & \texttt{propext, Classical.choice, Quot.sound} \\
Round trip $\lambda\to$CL$\to\lambda$ & \texttt{lam\_to\_cl\_to\_lam} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Selected entries from the Lean~4.37.1 kernel axiom audit of \texttt{CombinatoryLogic.lean} (namespace \texttt{CombinatoryLogic}; full 34-declaration log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).


\begin{thebibliography}{9}
\bibitem{schonfinkel1924}
M. Sch\"onfinkel, ``\"Uber die Bausteine der mathematischen Logik,'' \emph{Math. Ann.} \textbf{92} (1924), 305--316.
\bibitem{curry1930}
H.~B. Curry, ``Grundlagen der kombinatorischen Logik,'' \emph{Amer. J. Math.} \textbf{52} (1930), 509--536, 789--834.
\bibitem{church1936}
A. Church and J.~B. Rosser, ``Some properties of conversion,'' \emph{Trans. Amer. Math. Soc.} \textbf{39} (1936), 472--482.
\bibitem{debruijn1972}
N.~G. de Bruijn, ``Lambda calculus notation with nameless dummies, a tool for automatic formula manipulation, with application to the Church--Rosser theorem,'' \emph{Indag. Math.} \textbf{34} (1972), 381--392.
\bibitem{barendregt1984}
H.~P. Barendregt, \emph{The Lambda Calculus: Its Syntax and Semantics}, rev.\ ed., Studies in Logic and the Foundations of Mathematics, vol.~103, North-Holland, 1984.
\bibitem{takahashi1995}
M. Takahashi, ``Parallel reductions in $\lambda$-calculus,'' \emph{Inform. and Comput.} \textbf{118} (1995), no.~1, 120--127.
\bibitem{hindley2008}
J.~R. Hindley and J.~P. Seldin, \emph{Lambda-Calculus and Combinators: An Introduction}, 2nd ed., Cambridge University Press, 2008.
\bibitem{moura2021}
L. de Moura and S. Ullrich, ``The Lean 4 Theorem Prover and Programming Language,'' in \emph{CADE 28}, LNCS 12699, Springer, 2021, pp.~625--635.
\end{thebibliography}
\end{document}